\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\hypersetup{pdftitle={Prescribed torsion in fixed Betti rows of symmetric edge rings},pdfauthor={Eren Ercan}}
\title[Torsion in symmetric edge rings]{Prescribed torsion in fixed Betti rows of symmetric edge rings}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every nontrivial finite abelian group $A$ occurs as the only nonzero integral Koszul homology of a multigraded strand of a full symmetric edge ring in Betti row five. The graph is simple and bipartite, has any prescribed vertex connectivity at least two, diameter four and $O(\log |A|)$ edges for fixed connectivity. We determine the strand over every coefficient ring. A spanning-tree quotient preserves the entire homotopy type during vertex compression. Layered graphs then realize the Alexander dual by complete factorization fibres.
\end{abstract}
\maketitle
\tableofcontents

\section{A prescribed integral strand}
Let $G$ be a connected simple graph, $W=|V(G)|$, $E=|E(G)|$. We use the
full symmetric edge configuration
\[
 \mathcal{A}_G=\{(0,1)\}\cup
 \{(\pm(e_u-e_v),1):uv\in E(G)\},\qquad S_G=\mathbb N\mathcal{A}_G.
\]
For every commutative ring $C$, let $C[Y]$ have one variable for each
column, and put
\[
 B_i(h;C)=\operatorname{Tor}^{C[Y]}_i(C[S_G],C)_h,\qquad
 h=(z,T).
\]
The index of the Betti row is $T-i$. All variables act as zero on the
last argument. Integral torsion in a strand gives two adjacent rows
after reduction to a field. We prescribe the entire strand while
keeping both row indices and graph diameter fixed.

\begin{maintheorem}\label{index:maintheorem-800001}\label{top}
Let $A\ne0$ be a finite abelian group, $g=\log(2+|A|)$, and $k\ge2$.
There is a deterministic simple bipartite graph of vertex connectivity
exactly $k$, diameter four, and $O_k(g)$ vertices and edges with
\[
 B_i(h;C)\cong
 \begin{cases}
 A\otimes_{\mathbb Z} C&i=T-5,\\
 \operatorname{Tor}^{\mathbb Z}_1(A,C)&i=T-4,\\
 0&\text{otherwise}
 \end{cases}
\]
at an explicit multidegree, simultaneously for every $C$.
One can instead have rows $4,3$, diameter at most three, connectivity
at least $k$, and $O_k(g^{3/2})$ edges. One can also have rows $6,5$,
diameter five, connectivity exactly $k$ and $O_k(g)$ edges.
\end{maintheorem}

In all three constructions the rings are normal Gorenstein of codegree
one over fields and have squarefree initial ideals. For $A=\mathbb Z/p^r$
the first nonzero Bockstein occurs on page $r$.
The mechanism combines the divisor complex of Bruns and Herzog
\cite{BH}, Alexander duality \cite{BT}, and the centrally symmetric
configurations of Ohsugi and Hibi \cite{OH}. Two quantitative steps are
essential. We preserve all reduced homology in a compression of the kind
used by Newman \cite{New}, and then encode the complements of the
facets by paths of constant length. The two steps fit because after
compression the number of vertices is $O(\sqrt g)$ while the number
of triangles is $O(g)$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,draw=MidnightBlue]
\node (a) at (0,0) {$K_0$};
\node (b) at (3.6,0) {$Q$};
\node (c) at (7.4,0) {$K=Q\cup *B$};
\node (d) at (11.5,0) {$\Delta_h$};
\draw[->] (a)--node[above,font=\small]{colour} (b);
\draw[->] (b)--node[above,font=\small]{cone off $B$} (c);
\draw[->] (c)--node[above,font=\small]{dual and lift} (d);
\node[below,font=\small] at (0,-.25) {tree $D$};
\node[below,font=\small] at (3.6,-.25) {$B=\mathrm{im}(D)$};
\node[below,font=\small] at (7.4,-.25) {$K\simeq K_0$};
\node[below,font=\small] at (11.5,-.25) {$\Sigma^{m-1}K^*$};
\end{tikzpicture}
\end{center}
Here $*B$ denotes a cone with a new apex.

\section{Exact fibres from layered graphs}
Let $\Delta$ be a complex on $X$ with minimal nonfaces $N_j$, $j\in J$.
Write $n=|X|$, $m=|J|$, $n,m\ge2$. Let $R=\{(i,j):i\in N_j\}$
be nonempty and proper. Realize $R$ as reachability from $X$ to $J$
in a network with levels $0,\ldots,\ell$ and edges going forward
one level. Add a vertex $v$ in level one and a vertex $u$ in level
$\ell-1$, with stars $a_i:i\to v$, $c_j:u\to j$.
Set
\[
 z=\sum_{i\in X}e_i-\sum_{j\in J}e_j+(m-1)e_u-(n-1)e_v,
 \qquad T=n+m-2+\ell .
\]
Give level $r$ the potential $y=\ell-r$. Extra vertices have zero
margin. Extra edges must have absolute potential drop strictly less
than one.
\begin{theorem}[Path fibres]\label{index:theorem-800001}\label{path}
In the full symmetric edge ring the factorizations of $(z,T)$ are
exactly the squarefree monomials
\[
 \prod_{e\in P} Y_e \prod_{i'\ne i}a_{i'}\prod_{j'\ne j}c_{j'},
 \qquad P:i\leadsto j .
\]
The squarefree divisor complex satisfies
$\Delta_h\simeq\Sigma^{m-1}\Delta$. If $\Delta=K^*$ is the Alexander
dual of a complex $K$ on $X$, then
\begin{equation}\label{transfer}
 B_i(h;\mathbb Z)\cong\widetilde H_{i-m}(\Delta;\mathbb Z)
 \cong\widetilde H^{n+m-i-3}(K;\mathbb Z).
\end{equation}
Thus a class in cohomological degree $d$ occurs in row $d+\ell+1$.
\end{theorem}
\begin{proof}
The functional $t-y(z')$ on $(z',t)$ is nonnegative on the
configuration, vanishes at $h$, and vanishes precisely on the forward
old edges. The two star margins leave one source and one sink.
Integral flow decomposition in the acyclic network gives one path.

A face of $\Delta_h$ is a set of variables whose degree can be
subtracted from $h$ in the semigroup. Its facets are the displayed
supports. For an edge $e$, the sources reaching its tail and the sinks
reachable from its head form a rectangle in $R$. Choose a star indexed
outside one side of that rectangle. It occurs in every facet containing
$Y_e$. Sending $Y_e$ to this star and fixing all stars gives a
retraction contiguous to the identity. The image is
\[
 D=\bigcup_{j\in J}2^{J\setminus\{j\}}*L_j,\qquad
 L_j=\{S\subset X:N_j\not\subseteq S\}.
\]
For $m=1$ this expression is $L_1$. For $m>1$ the last piece and the
union of the others are cones. Their intersection has the same form
on $m-1$ indices with $L_j$ replaced by $L_j\cap L_m$. The union
is the suspension of that intersection up to homotopy. Induction
gives the assertion since $\bigcap L_j=\Delta$.

The strand of the Koszul complex has one basis vector for every face
of size $i$ in homological degree $i$, with the signed deletion
differential. Taking reduced homology and applying combinatorial
Alexander duality gives \eqref{transfer}.
\end{proof}

\begin{corollary}[Symmetries]\label{index:corollary-800001}
For any group preserving the indexed network and the two stars,
$B_i(h;C)$ is naturally
$\widetilde H_{i-m}(\Delta;C)\otimes_C\bigwedge^m C[J]$
as a group module, including in modular characteristic.
\end{corollary}
\begin{proof}
Inclusion of $D$ is equivariant and a homology isomorphism.
In the reduced Mayer--Vietoris double complex of its displayed cover,
each proper nonempty subfamily has conical intersection, with a
remaining index as apex. Only the full intersection survives, in
cover degree $m-1$. Ordering its indices supplies exactly the
orientation line $\bigwedge^m C[J]$.
\end{proof}

\section{Compressing a presentation without extra cycles}
\begin{lemma}\label{index:lemma-800001}\label{small}
There is a pure simplicial $2$-complex $K$ with $O(\sqrt g)$ vertices
and $O(g)$ triangles whose only nonzero reduced integral homology is
$H_1(K)=A$.
\end{lemma}
\begin{proof}
First construct a connected complex $K_0$ of bounded vertex degree
with $O(g)$ vertices. For a cyclic summand of order $q=(1b_1\cdots b_s)_2$,
start with $x_0$ and impose
\[
 x_i=x_{i-1}^2 x_0^{b_i}\quad(1\le i\le s),\qquad x_s=1 .
\]
Over $\mathbb Z[b_1,\ldots,b_s]$ the abelianized matrix reduces by
unimodular operations to units and $q_s$, with $q_0=1$,
$q_i=2q_{i-1}+b_i$. Indeed set $w_i=x_i-q_i x_0$ additively. The
relations become a unit triangular system in the $w_i$, followed by
$q_s x_0+w_s=0$.

For bounded degree, put one basepoint at each position of a path and
use a local copy $y_i$ of $x_0$ at position $i$. Set $y_0=x_0$, impose
$y_i=y_{i-1}$ along the path, and use $y_{i-1}$ in the $i$th relation.
Put $x_i$ at position $i$ as well. Each equation uses at most two
neighbouring positions, with transport along the path. Make the
generator loops triangles without interiors. For each relator take a
private polygon whose vertices $u_i$ map edgewise to the successive
vertices $v_i$ of its walk. Insert the triangles
\[
 (u_i,u_{i+1},v_{i+1}),\qquad (u_i,v_i,v_{i+1}),
\]
and cone off the private polygon. This triangulates a mapping cylinder
and disk. Adjacent images are distinct and repeated traversals use
distinct private edges. All degrees are bounded by an absolute constant.
Concatenate the paths for the summands by bridges. Contracting the base
tree leaves the presentation complex up to homotopy. The square cellular
boundary reduces to units and the cyclic orders, giving the asserted
homology.

Let $N=|V(K_0)|$, and let $D$ be a spanning tree. Colour vertices so
that the endpoints of every edge are distinct and all unordered edge
patterns are distinct. Here is a deterministic greedy rule. Cap each
colour class at $\lceil\sqrt N\rceil$. Avoid saturated colours, colours
within distance two, and colours already paired along an edge with any
coloured neighbour's colour. For maximum degree $b$ these three lists
exclude at most $\sqrt N$, $1+b^2$, and $b^2\lceil\sqrt N\rceil$
colours respectively. New edges have different patterns from one another
because their previously coloured endpoints have distinct colours.
Thus $O(\sqrt N)$ colours suffice.

Let $Q$ be the complex on colours generated by the images of the faces,
and $B$ the image graph of $D$. Distinct edges stay distinct, hence so
do triangles. The colouring identifies only vertices. Every vertex
lies on $D$, so the induced map
\[
                  K_0/D\longrightarrow Q/B
\]
is a homeomorphism. Indeed the quotient map is bijective off the
collapsed subcomplexes and the spaces are compact Hausdorff.
Attach a new cone on $B$ and call the result $K$. Collapsing this
contractible subcomplex yields $Q/B$, just as collapsing $D$ gives
$K_0/D$. Both collapses are homotopy equivalences. All bridges lie
in $D$ and every other edge was in a triangle, so $K$ is pure.
There are at most $N-1$ additional triangles.
\end{proof}

\begin{research}\label{index:research-800001}
Can every finite abelian group occur as the only nonzero integral
homology in row four of a complete strand with $O(\log(2+|A|))$
edges and bounded diameter? The issue is to keep path length one
without listing every nonincidence.
\end{research}

\section{Three graph diameters}
Take $\Delta=K^*$ for the pure complex in Lemma~\ref{small}.
Then $R=\{(i,j):i\notin F_j\}$ for the triangles $F_j$ of $K$.
The universal coefficient theorem gives $\widetilde H^2(K;\mathbb Z)=A$
up to isomorphism, with all other reduced cohomology zero.

\begin{lemma}[A linear number of edges]\label{index:lemma-800002}\label{rect}
The relation $R$ has a length-two realization with $O(g)$ edges and
exactly one path per allowed pair.
\end{lemma}
\begin{proof}
Partition the $n$ vertices recursively into at most
$b=\max(2,\lceil n^{1/3}\rceil)$ balanced children per block, stopping
at singletons. The depth is at most three. For a block $C$, each
nonempty proper pattern $S$ of children meeting a triangle defines a
rectangle
\[
 \left(C\setminus\bigcup_{D\in S}D\right)
 \times\{j:\{D\text{ child of }C:D\cap F_j\ne\varnothing\}=S\}.
\]
Use one middle vertex per nonempty rectangle. For $i\notin F_j$
the unique block on the chain of $i$ that meets $F_j$ but whose
child containing $i$ misses $F_j$ gives exactly one path.
There are $O(b^3)$ patterns per block. At each depth the total
input cost is $O(nb^3)=O(n^2)$, and each triangle meets at most
three blocks, giving output cost $O(m)$. Apply Lemma~\ref{small}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{top}]
Use Theorem~\ref{path} with $\ell=2$ and Lemma~\ref{rect}. For $\ell=3$
subdivide the final edges of this network once. For $\ell=1$ use
the $m(n-3)=O(g^{3/2})$ direct edges. In each case the integral strand
has only $A$ in degree $T-\ell-3$. A finite free integral complex splits
by Smith reduction into contractible summands and the two-term
invariant-factor complexes in the two consecutive degrees. Tensoring
with $C$ gives the stated groups. In the complex with differential
$p^r$, division by $p^j$ followed by reduction modulo $p$ first gives
a nonzero differential for $j=r$, proving the Bockstein claim.

We detail the completions, putting even levels on the left. In all
cases add complete bipartite core parts $P,Q$ on the left and right.

\emph{One step.} Use $k-1$ vertices on each side, with potentials
$2/3,1/3$ respectively. Join every old vertex to all opposite hubs.
Deleting at most $k-1$ vertices leaves hubs on both sides, or deletes
exactly one hub class. In the latter case every old vertex has an old
neighbour, so connectivity persists. Distances are at most three.

\emph{Two steps.} Use $k$ vertices per side, all at potential one.
Join each old middle vertex, including $u,v$, to all of $P$.
For each endpoint in $X\cup J$ add $k$ private right neighbours
of potential halfway between that endpoint and one, adjacent also
to all of $P$. Each right vertex sees $P$ and every old endpoint
reaches all of $P$ in two steps. A forbidden pair has no common
neighbour, so the diameter is four. Fewer than $k$ deletions leave
the core and a route from each surviving vertex to it. A vertex of
$Q$ has degree $k$.

\emph{Three steps.} Give both core parts size $k$ and potential $3/2$.
Add a right vertex of degree $k$ adjacent precisely to $P$, also at
potential $3/2$. Join old levels one and two to all of $P$ and $Q$
respectively. Give each source $k$ private right neighbours of
potential $9/4$ adjacent also to $P$, and each sink $k$ private left
neighbours of potential $3/4$ adjacent also to $Q$. The same deletion
argument works. The diameter is at most five. A forbidden source-sink
pair has potential difference three, so a path of length three would
have to be an old directed path. By bipartiteness the distance is five.

Every added edge has absolute potential drop less than one. For fixed
$k$ the completions add only linearly many edges in the vertex count.
\end{proof}

\section{Width, higher rows and sparse presentations}
\begin{proposition}\label{index:proposition-800001}\label{width}
There is also a diameter-four realization in Theorem~\ref{top} with
$O_k(g\log(2+g))$ edges and feedback vertex number, pathwidth,
treewidth and tree-depth all $O_k(\log(2+g))$.
\end{proposition}
\begin{proof}
Select a subset $I$ of $X$ independently with probability $1/4$ per
vertex. The rectangle $I\times\{j:F_j\cap I=\varnothing\}$ covers
each allowed pair with probability $(1/4)(3/4)^3$. Fixing the bits
successively to maximize the conditional expected coverage removes
at least this fraction of the remaining pairs. Hence $c=O(\log(nm))$
rectangles suffice deterministically. Multiple paths are permitted in
Theorem~\ref{path}. Delete the $c$ rectangle vertices, $u,v$ and $P$.
Only stars and isolated vertices remain. Adding the deleted vertices
to every bag of a width-one path decomposition, or on a chain above
a depth-two forest, gives bounds $c+k+3$ for both widths and $c+k+4$
for tree-depth. The deleted set has size $c+k+2$.
\end{proof}

\begin{proposition}[A fixed row in every dimension]\label{index:proposition-800002}
For fixed $d\ge2$ one can realize $A\otimes C$ in row $d+2$,
with all lower homological degrees zero, using $O_{d,k}(g^{1+1/d})$
edges and diameter at most three. In row $d+3$ one can do this
with $O_{d,k}(g)$ edges and diameter four.
\end{proposition}
\begin{proof}
Newman's bounded-degree construction, pattern colouring and top
cohomology calculation \cite[Lemmas 1--3 and \S6]{New} give a
$d$-complex with $n=O_d(g^{1/d})$ vertices, $m=O_d(g)$ top faces
and $H^d=A$. Keep only the subcomplex generated by the top faces.
Discarded codimension-one faces have zero coboundary, so the top
cohomology is unchanged. The direct network costs $m(n-d-1)$ edges.
For the two-step network use the proof of Lemma~\ref{rect} with
$b=\lceil n^{(d-1)/(d+1)}\rceil$. The depth is bounded in terms of
$d$, and the cost is $O_d(nb^{d+1}+m)=O_d(g)$. Now use
\eqref{transfer}. At $i_0=T-d-\ell-1$ all preceding groups vanish,
so base change gives the claimed answer. At $i_0+t$ for $t>0$ the
universal coefficient sequence has outer terms
$\widetilde H^{d-t}(K;\mathbb Z)\otimes C$ and
$\operatorname{Tor}_1^{\mathbb Z}(\widetilde H^{d-t+1}(K;\mathbb Z),C)$.
\end{proof}

\begin{proposition}[Three steps for arbitrary facet lists]\label{index:proposition-800003}
For a pure $d$-complex on $n$ vertices with $m$ facets, a unique-path
three-step network uses $O_d(n)$ internal vertices and
$O_d((n+m)\log\log(3+n))$ edges.
\end{proposition}
\begin{proof}
At a block of size $s$ use $\lceil s^{1/(d+2)}\rceil$ balanced
children. Join each input in a child to a vertex for that child,
then join this vertex to each pattern omitting the child, and each
pattern to its corresponding facets. Use only nonempty proper
patterns and separate vertices for each block. The unique separating
block argument still applies. Each block costs $O_d(s)$ middle edges
and $O_d(s^{(d+1)/(d+2)})$ internal vertices. Charging the latter
equally to its leaves gives a bounded sum per leaf by geometric
growth of ancestor sizes. The height is $O_d(\log\log(3+n))$
since child sizes are at most $s^{1-1/(d+2)}+1$. Each depth costs
$O_d(n+m)$ edges.
\end{proof}

\section{The ambient ring and its dual strands}
\begin{proposition}\label{index:proposition-800004}
For every connected $G$ the full ring over a field is normal
Gorenstein with a squarefree initial ideal, dimension $W$, regularity
$W-1$ and final shift $(0,2E)$. For $c=2E+1-W$,
\[
 \beta_{i,(z,T)}=\beta_{i,(-z,T)}
 =\beta_{c-i,(-z,2E-T)}=\beta_{c-i,(z,2E-T)}.
\]
\end{proposition}
\begin{proof}
The columns span the root lattice times $\mathbb Z$ by connectivity.
The polar of the symmetric edge polytope consists of potentials modulo
constants with edge differences bounded by one in absolute value.
It is integral by total unimodularity of the incidence matrix.
The only nonzero lattice points of the polytope are the signed edges.
Indeed the $\ell^1$ bound forces a root, and a distance potential
excludes any nonedge. Minimum total flow at integral divergence has
an integral optimum by the same unimodularity, giving normality by
padding with the zero column. Integral facet potentials show that
interior lattice points are exactly $(0,1)+S_G$. The canonical
module formula gives codegree one and $a$-invariant $-1$.
The squarefree initial ideal follows from \cite[Theorem~2.7]{OH}.
All columns sum to $(0,2E+1)$, so Gorenstein duality gives the final
shift after subtracting $(0,1)$. Sign reversal gives the other symmetry.
\end{proof}

For example take the projective plane with facets
\[012,013,024,035,045,125,134,145,234,235.\] Equivalently use its
Alexander dual, since complementary triples are precisely the missing
triangles. The one-step graph before adding hubs has $18$ vertices,
$46$ edges and $30$ factorizations at $T=15$. In characteristic two
the entries at $i=11,12$ are both one, with dual entries at $64,63$
in degree $77$. In other characteristics this whole strand vanishes.
With two hubs per side the graph has $22$ vertices and $86$ edges,
connectivity at least three, and dual entries at $140,139$ in degree
$157$. The opposite margins double the contribution at each indicated
standard bidegree. Universal coefficients preclude cancellation by
other multidegrees.

\begin{research}\label{index:research-800002}
Can an absolute bound on treewidth coexist with arbitrary integral
torsion in one fixed row of full symmetric edge rings? Proposition~\ref{width}
allows logarithmic growth even with prescribed connectivity.
\end{research}

\end{document}